\documentclass[11pt]{article}
\usepackage[margin=25mm,a4paper]{geometry}

\usepackage{amsmath,amssymb,amsthm,booktabs,array,mathtools,graphicx}
\usepackage[hidelinks]{hyperref}
\usepackage{microtype}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\draftnotes}{\paragraph{Generative AI disclosure.} The human investigator initiated and directed the research. OpenAI ChatGPT assisted with exploratory computation, mathematical derivation, code generation, literature searching, editing and manuscript preparation. Generative AI is not listed as an author.}
\author{T. daesaka}
\date{}

\title{Inferring Local Discrete Geometry from the Binary Read Sequence of Langton's Ant}
\hypersetup{pdftitle={Inferring Local Discrete Geometry from the Binary Read Sequence of Langton's Ant},pdfauthor={T. daesaka}}
\begin{document}
\maketitle
\begin{abstract}
We treat Langton's ant as an observation device for an unknown oriented quadrangulation. Only the sequence of colours read by the ant is supplied to the observer, not coordinates, cell identities or travel distances. From an all-white reset, the first two black-read times determine the valences of two opposite corners of the starting face. A second measurement with the entering side rotated once reconstructs all four ordered corner valences; this recovers the standard normalized face curvature and, with a separate uniform face-enumeration assumption, Euler characteristic. Exact experiments on 16 finite meshes comprise 11,730 two-direction probes and 23,460 single-trace starting poses. On this finite catalogue, the exact minimum uniform prefix length separating different ordered starting-face valence tuples is 166 reads. An expanded catalogue of 51,108 poses remains separated at 256 reads. These results do not identify faces or entire surfaces. We prove obstructions to unrestricted metric identification and uniformly bounded identification of global topology and distinguish active reset-assisted measurement from passive single-trace observation.
\end{abstract}
\noindent\textbf{Keywords:} Langton ant; inverse problem; quadrangulation; combinatorial curvature; identifiability\par\medskip
\section{Introduction}
Symbolic sequences of generalized ants already encode aspects of the underlying graph \cite{gajardo}. We ask an inverse question: which geometric quantities can be recovered from an all-white ant's finite binary output? The answer depends strongly on the experimental protocol. We distinguish a single passive observation, a controlled reset and change of entering side, and the much stronger ability to select all faces of an unknown finite surface. Our novelty candidate is the explicit short reset-assisted probe and a finite-catalogue identifiability experiment, not the known curvature identities themselves.

\section{Class of spaces and observation model}
Let $\mathcal Q$ be a connected, oriented, boundaryless quadrangulation of a surface. Each closed face is a simple four-sided disk with four distinct vertices, every edge has two incident faces, and different closed faces intersect in either the empty set, one vertex or one edge. The link of each vertex is a cycle and its degree $q(v)\ge3$ is finite. The input may be finite or locally finite infinite.

A pose is a face and an entering side. Read its bit, leave by the next cyclic side for white or previous cyclic side for black, flip the current bit, and cross the chosen side. Time is zero-indexed at the read. Cyclic order is oriented consistently between faces. At reset every cell is white. The observer records only the read bits and knows the chosen starting-side change, not the internal cell numbers.

\section{Deterministic local measurements}
Number the corners of a starting face in cyclic order $v_0,v_1,v_2,v_3$, beginning with the vertex about which the first white turn rotates. Write $q_i=q(v_i)$.
\begin{theorem}[Opposite-corner probe]\label{thm:probe}
Let $t_1<t_2$ be the first and second times at which a black bit is read. Then
\[
t_1=q_0,\qquad t_2=q_0+q_2+1.
\]
Thus $q_0=t_1$ and $q_2=t_2-t_1-1$ can be recovered after $q_0+q_2+2$ reads, including the last black read.
\end{theorem}
\begin{proof}
Successive white turns traverse the incident faces of $v_0$ in cyclic order. All are distinct and white until the root face is reached again after $q_0$ updates, with the original entering side. This is the first black read.

The black turn at the initial face selects the other exit side, which sends the next white turns around the opposite vertex $v_2$. To see the opposite-corner choice using side indices, entry at side $0$ exits side $1$ on white and side $3$ on black. At the neighbouring face, consistent orientation reverses the common edge, so the next white turn follows the endpoint of side $3$ opposite its endpoint on side $0$. That is the corner opposite the first white-turn corner. The two vertex stars share only the root face: another common face would share both opposite root vertices, contrary to the face-intersection hypothesis. The following $q_2-1$ new faces are consequently white. Returning around the second star reaches the root at time $q_0+q_2$ with entering side $2$; the root was cleared at $t_1$. Its white turn exits side $3$, towards the first face just visited in the second star, which is now black. This proves the second time formula.
\end{proof}

\begin{corollary}[Four corners from two resets]
Repeat the probe after resetting to all white and rotating the root entering side by one. This recovers $q_1,q_3$ in addition to $q_0,q_2$. The total read count of both experiments is $q_0+q_1+q_2+q_3+4$.
\end{corollary}
The method does not assume that the observer detects visits to the root. The first two black-read times encode them. The reset and known one-side rotation are essential to this guarantee.

\section{Curvature and controlled global measurements}
Give every face the metric of a unit Euclidean square and glue along sides. The angular defect at $v$ is $\Omega(v)=2\pi-(\pi/2)q(v)$. Distributing this defect equally among the incident faces gives the normalized face curvature
\[
\kappa(f)=\frac{\Omega(f)}{2\pi}=
\sum_{v\in f}\frac1{q(v)}-1.
\]
This is the standard combinatorial face-curvature formula for quadrangles (see \cite{keller}). Theorem~\ref{thm:probe} and its corollary provide an operational means of measuring this quantity. For a regular square tessellation $\{4,q\}$, $\kappa=4/q-1$, which distinguishes positive, zero and negative combinatorial curvature from just one first-black time. For geodesic regular squares in a constant curvature $K$ metric, Gauss--Bonnet gives $K A=2\pi(4/q-1)$ with face area $A$. It does not give $K$ without a scale or area measurement.

\begin{proposition}[Controlled evaluation of Euler characteristic]
Suppose the surface is closed and finite, and a distinct starting-face selection provides access to every face exactly once. Two reset probes per face determine
\[
\chi(\mathcal Q)=\sum_{f\in\mathcal Q}\kappa(f).
\]
For known connected, closed, orientable surfaces the genus is $1-\chi/2$.
\end{proposition}
\begin{proof}
Summing $1/q(v)$ across all incidences gives one for each vertex, so the right-hand side is $V-F$. Since $4F=2E$, this is $V-E+F$.
\end{proof}
If uniform sampling of faces and entering sides is instead available, the population identity is $\chi/F=4\mathbb E[1/t_1]-1$. These are controlled measurement formulas, not a theorem of global reconstruction from one trajectory. Without knowing $F$, uniform probes directly estimate normalized curvature density rather than $\chi$ itself; nonuniform trajectory sampling is a different statistical problem.

\section{Computational experiment}
We construct 16 finite oriented quad meshes: six cubical sphere subdivisions ($m=1,2,3,4,6,10$ per face side), three regular square tori ($n=5,10,20$), three connected sums of tori of genus 2, 3 and 4, and four irregular tori formed by 0, 30, 100 or 300 random valid edge flips in a fixed periodic triangulation and then subdividing each triangle into three quadrangles. The random generator is seeded. Adjacencies are obtained from reversed oriented edge pairs; vertex degrees are independently counted from the face lists. The code tests simple quadrangles and face incidence. These are deterministic finite validation sets, not independent random draws from a distribution of all surfaces.

For all 5,865 faces, the two probes are compared against the actual corner degrees. All 11,730 probes have zero pair errors, all face-curvature estimates agree with direct counts, and all Euler characteristics agree exactly as rational numbers. The greatest individual probe length is 22 reads.
\begin{table}[!htbp]
\centering\small
\begin{tabular}{lrrrl}
\toprule
Family&Meshes&Faces&Probes&True and recovered $\chi$\\\midrule
Cubical spheres&6&996&1992&2\\
Square tori&3&525&1050&0\\
Connected sums&3&888&1776&$-2,-4,-6$\\
Irregular tori&4&3456&6912&0\\\midrule
Total&16&5865&11730&All exact\\\bottomrule
\end{tabular}
\caption{Controlled two-probe validation. Each mesh is used in full, not merely a sample of faces.}
\end{table}

\subsection{Passive observation without a reset}
For the single-trace experiment, all four starting ports of every face are used; there are 23,460 root poses. For each pose we record the prefix of length $L$ and its target tuple, the four valences in orientation-relative cyclic order. We partition the full finite catalogue by equal prefixes. A pose is called ambiguous if its prefix class contains multiple target tuples. The following table gives the exact number of ambiguous poses (not the number of surfaces, and not cross-validation accuracy).
\begin{table}[!htbp]
\centering
\begin{tabular}{rrrr}
\toprule
Reads $L$&Distinct prefixes&Ambiguous poses&Unambiguous fraction\\\midrule
16&46&16293&30.55\%\\
32&323&12896&45.03\%\\
64&3030&3427&85.39\%\\
128&7259&41&99.83\%\\
256&9980&0&100\%\\
512&10651&0&100\%\\\bottomrule
\end{tabular}
\caption{Single-trace identifiability within a known finite catalogue. A prefix class can still contain multiple meshes, faces or poses with the same valence tuple.}
\end{table}
\paragraph{Exact minimum on the original catalogue.}
The 256-read words were sorted lexicographically with their target tuples. For any prefix length $L$, equal length-$L$ prefixes form contiguous intervals in this ordering. An interval containing different targets must therefore contain adjacent entries with different targets. It follows that if $d$ is the largest common-prefix length among adjacent entries with unequal targets, the minimum sufficient prefix length is exactly $d+1$. The calculation gives $d=165$, so
\[
L_{\min}=166.
\]
A witness occurs on the 300-flip irregular torus: in the zero-based face and entering-port enumeration of \texttt{probe.py}, faces 438 and 572 at port 2 have target tuples $(4,13,4,3)$ and $(4,12,4,3)$, respectively, and agree for 165 reads but differ at read 166. The full lexicographic check establishes sufficiency at 166 as well as the witness-based lower bound.

\paragraph{Expanded catalogue.}
We additionally constructed eight irregular quad tori by using seeds $1,2,3,4$ and 100 or 300 valid flips for each seed, with the same $12\times12$ starting periodic triangulation and subdivision procedure. Adding their 27,648 starting poses to the original 23,460 yields 51,108 poses. No different targets share a 256-read prefix in this pooled catalogue. These are eight additional deterministic meshes, not a random population or a held-out classifier assessment. Only 350 of the 27,648 added poses have a prefix present in the original catalogue; the pooled separation must not be interpreted as successful prediction using an existing lookup table. The code \texttt{review\_traces.py} performs both checks and records the witness and pooled count.

A lookup table trained and evaluated on the same catalogue is not a statistical generalisation result. Neither result supplies an observation guarantee for arbitrary unknown meshes or identifies the background surface.

\section{Non-identifiability theorems}
\begin{proposition}[Metric invariance]
If two realizations have the same oriented combinatorial incidence structure with corresponding initial pose and colouring, their entire read sequences coincide, regardless of their edge lengths, angles or embeddings.
\end{proposition}
\begin{proof}
The transition only uses the cyclic order of sides, adjacent face and bit. The combinatorial isomorphism conjugates each update, so conjugates the entire trajectory. It therefore preserves the read word.
\end{proof}
Thus no purely binary observation can recover the absolute metric scale or a general continuous curvature field without geometric assumptions. The angular-defect model was an extra, explicit choice.

\begin{proposition}[No uniform local observation length without a degree bound]\label{prop:no-uniform}
For every fixed $N$, there exist two all-white rooted quadrangulated spheres in the stated class whose first $N$ bits agree but whose ordered initial corner-valence tuples differ.
\end{proposition}
\begin{proof}
Triangulate a sphere as a bipyramid over an $m$-gon ($m\ge\max(3,N)$). Insert a vertex in each edge and one in each triangular face, and split each triangle into three quadrangles, each containing one original vertex, the two adjacent edge midpoints, and the face centre. These are simple quadrangles with proper face intersections; their vertex links are cycles and all degrees are at least three. The poles have valence $m$, the edge midpoints have valence four and face centres valence three. Select a starting face and port whose first white turns circulate about a pole. The first $m$ reads are zero by Theorem~\ref{thm:probe}. Using bipyramids over $m$ and $m+1$ sides gives identical prefixes of length $N$ but different first corner valences. The claim follows.
\end{proof}

\begin{proposition}[Finite-locality obstruction]
For an all-white trajectory observed for $N$ reads, any change to the tiling outside a preserved patch containing all read cells and their used transition incidences leaves the observed prefix unchanged. In particular, for every fixed $N$ there are closed oriented quadrangulated surfaces of different genera with identical $N$-read prefixes from suitable roots. Thus no algorithm using a uniformly bounded number of reads can identify genus over the entire class.
\end{proposition}
\begin{proof}
The first assertion follows by induction on reads. To show the second assertion for every $N$, take a sufficiently large periodic square torus and choose a root far from one designated face: a ball of graph radius $N+1$ about the root does not contain that face or its neighbours. Remove the designated face and glue in a sufficiently large punctured quadrangulated torus along the four boundary edges, reversing boundary orientation. Use simple face-to-face square tori with side lengths large enough that the two seams have no repeated vertices. The resulting connected sum has genus two rather than one and identical transition incidences at the first $N$ reads, which remain inside the common ball. Both initial boards are white. Hence these distinct genera have identical length-$N$ read words. This argument addresses uniform finite observation horizons; it does not rule out a procedure whose stopping time is finite but depends on the input trace.
\end{proof}
For a single unknown initial colouring, even the first-black-time identity need not hold: an initially black cell on the first star can terminate the first white run prematurely. All positive recovery statements assume a known all-white start.

\section{Discussion}
The local measurement theorem is a simple but exact probe of combinatorial geometry. It motivates active experiments combining controlled placement and resets, and passive experiments where longer words may reveal additional structure. Important open questions include a bound depending on a prescribed maximum vertex degree for all four corner degrees with no reset, existence of a pointwise finite stopping rule for local or global identification, separation of larger neighbourhoods, optimal observation strategies, and identifiability under restricted random or unknown initial colouring. The positive finite catalogue result concerns corner-valence tuples, while the impossibility results show why global and metric reconstruction require additional observations. The relation to earlier symbolic-dynamics and graph-reconstruction literature warrants a fuller novelty audit.

\paragraph{Reproducibility.} The supplementary files accepted by Hexagon are included in the ancillary directory; the complete working archive also includes source and data formats not supported by Hexagon.  The archive contains \texttt{probe.py}, \texttt{single\_trace.py}, \texttt{review\_traces.py}, the mesh generation code and all CSV outputs. All three scripts use Python's standard library. Exact incidence and integer/rational arithmetic are used; no coordinates or IDs enter the measured features.\draftnotes
\end{document}